\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm,top=27mm,bottom=26mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype,fancyhdr,titlesec,xcolor}
\definecolor{ink}{HTML}{15364B}
\definecolor{link}{HTML}{13566A}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={Integrated minimax rates for invariant densities of diffusions in anisotropic Nikol'skii classes},
 pdfauthor={Beh Coulibaly and Idriss Olivier Bado},pdfdisplaydoctitle=true]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .4ex minus .4ex}{1ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .3ex}{.75ex}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}
\newcommand{\Risk}{\mathcal R}
\newcommand{\Lop}{\mathcal L}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ve}{\varepsilon}
\newcommand{\bta}{\boldsymbol\beta}
\newcommand{\al}{\boldsymbol\alpha}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ph}{\varphi}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\kl}{\mathrm{KL}}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Div}{div}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{17.5}{22}\selectfont\bfseries\color{ink}
Integrated minimax rates for invariant densities\\[2pt]
of diffusions in anisotropic Nikol'skii classes\par}
\vspace{.85em}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}cc@{}}
{\large Beh Coulibaly} & {\large Idriss Olivier Bado}\\[2pt]
{\small\href{mailto:beh.coulibaly@etu.univ-amu.fr}{\nolinkurl{beh.coulibaly@etu.univ-amu.fr}}} &
{\small\href{mailto:idriss-olivier.BADO@etu.univ-amu.fr}{\nolinkurl{idriss-olivier.BADO@etu.univ-amu.fr}}}
\end{tabular*}
\end{center}
\begin{quotation}
\small\noindent
\textbf{Abstract.}
We estimate the invariant density of a continuously observed stationary
diffusion under integrated squared loss. We assume uniform ellipticity,
radial dissipativity, globally Lipschitz $C^1$ coefficients and explicit
bounds on the class radii. For ordered anisotropic Nikol'skii exponents
$\beta_j$, put $\gamma_j=\max(\beta_j,2)$ and
$q=\sum_{j=3}^d1/\gamma_j$. In dimensions three through six the minimax rate is
$\{[1+(\gamma_2^{-1}-\gamma_3^{-1})\log T]/T\}^{2/(2+q)}$.
In higher dimensions the same formula holds if $\beta_5\ge2$ or
the covariance function is known. Iterated quadratic covariation
yields a correction to the high frequencies of the occupation measure.
Orthogonal perturbations of the drift explain the logarithm. When all
$\beta_j\le1$ and $d>6$, local changes of speed give a different
minimax rate, $T^{-2/(d-2)}$, for unknown covariance.
\end{quotation}
\smallskip
{\small\noindent\textit{Keywords.} Invariant density, ergodic diffusion, anisotropic smoothness,
occupation measure, integrated squared error, minimax lower bound.\par}

\section{Introduction}

How much of the difficulty of estimating a density at a single point
survives when the loss is averaged over space? For an ergodic diffusion,
this question is particularly delicate in two directions. On time scales
over which those directions have been explored but the others have barely
moved, the covariance of a local occupation average admits a bound proportional to
the reciprocal of time. Integrating this contribution produces a logarithm.
To show that every estimator pays the same price, one must construct
alternatives that are difficult to distinguish over a set of positive volume.

Fix $d\ge3$ and consider the stationary solution of
\begin{equation}\label{eq:sde}
 \mathrm dX_t=b(X_t)\dd t+\sigma(X_t)\dd W_t,\qquad 0\le t\le T,
 \qquad X_0\sim\pi(x)\dd x ,
\end{equation}
where $W$ is a standard $d$-dimensional Brownian motion. We observe the
entire path. Both coefficients may be unknown. Our object of interest is
the density $\pi$ of the invariant probability, and we measure the error
on a compact set $A\subset\R^d$ of positive Lebesgue measure or on
$\R^d$ itself.

Strauch~\cite{Strauch} studied adaptive estimation under sup-norm loss
on anisotropic H\"older classes. Amorino and Gloter~\cite{AG} identified
the two pointwise minimax regimes, derived integrated upper bounds and
constructed adaptive estimators. In their notation, the logarithm appears
when $\beta_2<\beta_3$ and disappears when $\beta_2=\beta_3$. Their
lower bounds concern estimation at a point. A perturbation tailored to one
point can have vanishingly small integrated energy. Moreover, the
directional $L^2$ conditions considered here allow local singularities
that preclude a uniform pointwise bias estimate of the same order.

Our lower bound uses a separate sign for every spatial translate at
every admissible resolution in the first two coordinates. Increasing the
common resolution by one doubles the gradient scale, so we halve each
coefficient to keep the information per sign bounded. The number of
translates quadruples. These two changes cancel in squared error. As a
result, the risk is proportional to the number of admissible resolutions.
This count also governs the ratio of two bandwidths.

For low smoothness the observation scheme is essential. Quadratic
variation recovers the covariance along the path. Taking one further
covariation with the observed process recovers a directional derivative.
We use it to estimate the part of the high-frequency signal that the
stationary equation attributes to the covariance.

\newpage
\section{Model and main results}\label{sec:main}

\subsection{Diffusions and directional smoothness}

Write $a=\sigma\sigma^\top$. Fix positive constants $K_0,c_0,R_0$ and
$0<\lambda\le\Lambda$. We assume that $b$ and $\sigma$ are $C^1$ and
\begin{align}
 \Lip(b)\vee\Lip(\sigma)&\le K_0,\qquad
           \lambda I_d\le a(x)\le\Lambda I_d,\quad x\in\R^d,
           \label{eq:regularity}\\
 \ip{x}{b(x)}&\le-c_0|x|,\qquad |x|\ge R_0.
           \label{eq:drift}
\end{align}
We use the Euclidean norm and its induced matrix norm. The drift may
grow linearly. Lemma~\ref{lem:erg} proves existence and uniqueness of
the invariant law with uniform bounds.

For $e_j$ the $j$th coordinate vector, let
$\Delta_{j,t}f(x)=f(x+te_j)-f(x)$. Given
$0<\beta_1\le\cdots\le\beta_d$, set $m_j=\lfloor\beta_j\rfloor+1$ and
\[
 [f]_{j,\beta_j}
 =\sup_{t\ne0}|t|^{-\beta_j}\norm{\Delta_{j,t}^{m_j}f}_2,
 \qquad
 \N_2(\bta,L)=
 \{f\in L^2(\R^d):[f]_{j,\beta_j}\le L_j,\ 1\le j\le d\}.
\]
Here and below an unsubscripted domain in $\norm{\cdot}_2$ is $\R^d$.
The use of a strictly higher difference order also specifies the
convention at integer exponents.

Let $\Sigma_1$ consist of all pairs satisfying
\eqref{eq:regularity}--\eqref{eq:drift} with
$\pi\in\N_2(\bta,L)$ and $\norm{\pi}_\infty\le Q$, for fixed
$L_j,Q>0$. For a fixed $K_a>0$ put
\[
 \Sigma_2=\{(b,\sigma)\in\Sigma_1:\Lip(Da)\le K_a\}.
\]
This extra condition concerns the covariance matrix, which may still be
unknown and state dependent. Define
\[
 \Risk_T(A,\Sigma)=\inf_{f}\sup_{(b,\sigma)\in\Sigma}
       \E_{b,\sigma}\norm{f(X_{[0,T]})-\pi}_{L^2(A)}^2 ,
\]
where the infimum runs over measurable estimators based on the observed
path. The smoothness indices are available to the estimator.

\subsection{Rates and the transition between regimes}

For any ordered positive vector $\al$ write
\begin{align}
 q(\al)&=\sum_{j=3}^d\alpha_j^{-1},&
 D(\al)&=\alpha_2^{-1}-\alpha_3^{-1},&
 \ell_T(\al)&=1+D(\al)\log T, \label{eq:q}\\
 U_T(\al)&=\left(\frac{\ell_T(\al)}{T}\right)^{2/(2+q(\al))},&
 V_T(\al)&=\left(\frac{\ell_T(\al)}{T}\right)^{2/q(\al)}.
 \label{eq:rates}
\end{align}
Set $\bta^{(r)}=(\beta_j\vee r)_{j=1}^d$ for $r=1,2$.
The two vectors reflect regularity forced by the stationary equation.

\paragraph{Condition for the lower bounds.}
Let $\ph$ be the standard Gaussian density on $\R^d$. We require
\begin{equation}\label{eq:slack}
 \lambda<1<\Lambda,\quad K_0>\tfrac12,\quad c_0<R_0/2,\quad
 Q>\norm{\ph}_\infty,\quad L_j>[\ph]_{j,\beta_j}\quad(1\le j\le d).
\end{equation}
These inequalities leave room for local perturbations of
$b_0(x)=-x/2$, $\sigma_0=I_d$. They are sufficient conditions on the
radii of the classes. No such margin is needed for an upper bound.

All comparisons below use positive constants independent of $T$ and of
the individual diffusion. In particular, $u_T\asymp v_T$ means that
both ratios stay bounded for large $T$. We use natural logarithms except
when specifying dyadic resolutions.

\newpage
\begin{theorem}[Integrated minimax rates]\label{thm:main}
Let $A$ be compact with $|A|>0$ or let $A=\R^d$. Assume
\eqref{eq:slack} for the lower bounds. Write $\al=\bta^{(1)}$,
$\boldsymbol\gamma=\bta^{(2)}$ and $q_2=q(\boldsymbol\gamma)$.
When the entire covariance function is supplied, define
\[
 \Risk_T^{\,a}(A,\Sigma_1)=\inf_f\sup_{(b,\sigma)\in\Sigma_1}
    \E_{b,\sigma}\norm{f(X_{[0,T]},a)-\pi}_{L^2(A)}^2 .
\]
\begin{enumerate}
\item For every $d\ge3$ and every positive smoothness vector,
\begin{equation}\label{eq:exact}
 \Risk_T(A,\Sigma_2)\asymp
 \Risk_T^{\,a}(A,\Sigma_1)\asymp U_T(\boldsymbol\gamma).
\end{equation}
\item With unknown covariance, if $3\le d\le6$ or if $d\ge7$ and $\beta_5\ge2$, then
\begin{equation}\label{eq:rough}
 \Risk_T(A,\Sigma_1)\asymp U_T(\boldsymbol\gamma).
\end{equation}
For fixed exponents and $d\ge5$, the same conclusion holds whenever
$p=\sum_{j=5}^d1/\alpha_j<q_2$, or $p=q_2$ and $\alpha_4=\alpha_5$.
\item If $d\ge5$ and $\beta_5\le1$, then
\begin{equation}\label{eq:two}
 \Risk_T(A,\Sigma_1)\asymp
       \max\{U_T(\boldsymbol\gamma),V_T(\al)\}.
\end{equation}
\end{enumerate}
Except for the extension explicitly stated for fixed exponents, the
comparisons hold uniformly for $0<\beta_-\le\beta_1\le\cdots\le
\beta_d\le\beta_+<\infty$ with the other constants fixed and the
lower-bound margins in \eqref{eq:slack} bounded away from zero.
\end{theorem}

\paragraph{The logarithmic boundary.}
For fixed indices, in the range of \eqref{eq:rough} the rate is
\[
 U_T(\boldsymbol\gamma)\asymp
 \begin{cases}
  (\log T/T)^{2/(2+q_2)},&\gamma_2<\gamma_3,\\
  T^{-2/(2+q_2)},&\gamma_2=\gamma_3.
 \end{cases}
\]
In particular, if $\beta_2<\beta_3=2$, both effective indices equal
two. The logarithm disappears. For instance in dimension three,
$(1.7,1.8,2)$ gives $T^{-4/5}$, whereas $(1.7,1.8,4)$ gives
$(\log T/T)^{8/9}$. If $D(\boldsymbol\gamma)=(\log T)^{-1/2}$,
the uniform rate has the intermediate factor $1+\sqrt{\log T}$
inside the power.

\paragraph{A change at dimension six.}
If every $\beta_j\le1$, then in all dimensions the risk on $\Sigma_1$
has order
\[
 \max\{T^{-4/(d+2)},T^{-2/(d-2)}\}.
\]
The two terms coincide at $d=6$. Above six, a region that the path fails
to visit can create more error than uncertainty about the drift.

\paragraph{Equal smoothness above dimension six.}
Suppose $d\ge7$ and all exponents equal $s\in[1,2]$. Then
$p=(d-4)/s$, $q_2=(d-2)/2$ and $\alpha_4=\alpha_5$.
Thus for fixed $s$,
\[
 \frac{2(d-4)}{d-2}\le s\le2
 \quad\Longrightarrow\quad
 \Risk_T(A,\Sigma_1)\asymp T^{-4/(d+2)} .
\]
For example, in dimension seven the rate is $T^{-4/9}$ throughout
$[6/5,2]$, including the endpoint $s=6/5$ where $p=q_2$.

Section~\ref{sec:upper} treats occupation averages,
Section~\ref{sec:correct} constructs the corrected estimator, and
Sections~\ref{sec:lower} and \ref{sec:speed} prove the two lower bounds.

\newpage
\section{The occupation estimator and its risk}\label{sec:upper}

For a product kernel $K=\prod_{j=1}^d K_j$ with bounded, compactly
supported factors of integral one and $h\in(0,1]^d$, put
\[
 K_h(z)=\prod_{j=1}^d h_j^{-1}K_j(z_j/h_j),
 \qquad
 \widehat\pi_{h,T}(x)=\frac1T\int_0^T K_h(x-X_t)\dd t .
\]
Write $h_{(1)}\le\cdots\le h_{(d)}$ for the ordered bandwidths. The
quantity governing the variance is
\begin{equation}\label{eq:geometry}
 G(h)=\frac{1+\log(h_{(3)}/h_{(2)})}{\prod_{j=3}^d h_{(j)}} .
\end{equation}
In particular, $G$ is independent of the smallest bandwidth.

\begin{proposition}[Global risk bound]\label{prop:risk}
For each $r\in\{1,2\}$ and $\al=\bta^{(r)}$, there is a product kernel
such that, for $T\ge2$,
\begin{equation}\label{eq:risk}
 \sup_{(b,\sigma)\in\Sigma_r}\E\norm{\widehat\pi_{h,T}-\pi}_2^2
 \le C\left\{\sum_{j=1}^d h_j^{2\alpha_j}+\frac{G(h)}{T}\right\}.
\end{equation}
For every fixed kernel of the stated type, the integrated variance on
$\R^d$ at the Gaussian reference model is bounded below by $c_KG(h)/T$.
\end{proposition}

\subsection{Uniform ergodicity and smoothing}

Let $P_t$ be the transition semigroup, $p_t(y,z)$ its density and
$\Phi_t(y)$ the solution of $\dot\Phi_t=b(\Phi_t)$ starting at $y$.
Write $w(y)=(1+|y|^2)^{1/2}$.

\begin{lemma}\label{lem:erg}
There is a unique invariant probability $\mu(\dd x)=\pi(x)\dd x$.
For some $\eta,\rho>0$ and $W_*(y)=\exp(\eta w(y))$,
$\mu W_*+\norm{\pi}_\infty\le C$. Uniformly for $0<t\le1$,
\begin{equation}\label{eq:heat}
 c t^{-d/2}e^{-C|z-\Phi_t(y)|^2/t}
 \le p_t(y,z)\le C t^{-d/2}e^{-c|z-\Phi_t(y)|^2/t}.
\end{equation}
For $t\ge1$ and $f\in L^1(\R^d)$,
\begin{equation}\label{eq:mix}
 |P_t f(y)-\mu f|\le C e^{-\rho t} W_*(y)\norm{f}_1 .
\end{equation}
\end{lemma}

\begin{proof}
If $b(0)\ne0$, apply \eqref{eq:drift} at $R_0 b(0)/|b(0)|$ and use
the Lipschitz bound. This gives $|b(0)|\le K_0 R_0-c_0$.
In particular, $|b(y)|\le Cw(y)$. The hypotheses of the two-sided
density estimate of Menozzi, Pesce and Zhang~\cite[Theorem 1.2(i) and
Remark 1.3]{MPZ} hold with common constants. The drift is Lipschitz, so
the centre can be taken to be its ordinary flow, giving \eqref{eq:heat}.
Gronwall's inequality yields $|\Phi_t(y)-y|\le Ct w(y)$ for $t\le1$.
Consequently $p_1$ is uniformly bounded above, and it is bounded below
by a positive constant on each fixed product of two balls.

For the generator $\Lop=b\cdot\nabla+\tfrac12 a:D^2$, differentiation
gives
\[
 \frac{\Lop W_*}{W_*}
 \le \eta\frac{\ip{y}{b(y)}}{w(y)}
     +\frac{\eta d\Lambda}{2w(y)}+\frac{\eta^2\Lambda}{2}.
\]
First take $\eta>0$ small and then $|y|$ large. By \eqref{eq:drift}
we have $\Lop W_*\le-\nu W_*+B$ for uniform $\nu,B>0$.
It\^o's formula stopped on balls, followed by Fatou's lemma, gives
$P_1W_*\le\theta W_*+B_1$, with $\theta=e^{-\nu}<1$ and
$B_1=B(1-\theta)/\nu$. Choose $R>2B_1/(1-\theta)$ large enough that
$\{W_*\le R\}$ is nonempty. On this set the lower bound for $p_1$
gives a common minorization by a positive multiple of the uniform law
on the unit ball.

The quantitative Harris theorem of Hairer and Mattingly
\cite[Theorems 1.2 and 1.3]{HM} now gives a unique invariant law $\mu$
for $P_1$ and
\[
 |P_n g(y)-\mu g|\le C e^{-\rho n} W_*(y)\norm{g}_\infty
 \qquad (n\in\mathbb N_0).
\]
The drift bound gives $\mu W_*\le B_1/(1-\theta)$ by iteration from a
fixed point and truncation. Since $\mu P_u$ is invariant for $P_1$,
uniqueness implies $\mu P_u=\mu$ for all $u\ge0$. In particular,
$\pi(z)=\int p_1(y,z)\,\mu(\dd y)$ is bounded. Finally write
$t=n+u+1$ with $0\le u<1$. Apply the preceding estimate to
$g=P_uP_1 f$ and use
$\norm{P_1 f}_\infty\le C\norm{f}_1$. This last smoothing step prevents
an inverse bandwidth factor from entering the long-time bound.
\end{proof}

\subsection{Regularity supplied by the stationary equation}

\begin{lemma}\label{lem:sob}
For some $\tau>0$,
$\norm{e^{\tau w}\nabla\pi}_2\le C$ uniformly on $\Sigma_1$. On $\Sigma_2$ one also has
$\norm{D^2\pi}_2\le C$. All derivatives here are weak derivatives.
\end{lemma}

\begin{proof}
Write $(\Div a)_i=\sum_j\partial_j a_{ij}$. By stationarity on smooth
compactly supported test functions,
\begin{equation}\label{eq:stationary}
 \Div(a\nabla\pi)=\Div F,\qquad F=(2b-\Div a)\pi
\end{equation}
in distributions. Let $W_0=e^{\tau w}$ for $0<\tau<\eta/4$.
Since $|b|\le Cw$, $\pi$ is bounded and $\mu e^{\eta w}\le C$,
we have $\norm{W_0\pi}_2+\norm{W_0 F}_2\le C$.

Let $\zeta_\ve$ be a standard smooth mollifier supported on the ball of
radius $\ve\le1$ and $u_\ve=\zeta_\ve*\pi$. Convolving
\eqref{eq:stationary} gives
$\Div(a\nabla u_\ve)=\Div(F*\zeta_\ve+R_\ve)$, where
\begin{align*}
 (R_\ve)_i(x)=\sum_j\int
 \big[&(a_{ij}(x)-a_{ij}(y))\partial_j\zeta_\ve(x-y)\\
      &+(\partial_j a_{ij})(y)\zeta_\ve(x-y)\big]\pi(y)\dd y .
\end{align*}
The $L^1$ norm of $|z|\,|\nabla\zeta_\ve(z)|$ is independent of $\ve$.
Since $W_0(x)\le e^\tau W_0(y)$ when $|x-y|\le1$, Young's inequality gives
$\norm{W_0R_\ve}_2+\norm{W_0(F*\zeta_\ve)}_2+\norm{W_0u_\ve}_2\le C$.
Testing by $W_0^2u_\ve$ and using $|\nabla W_0|\le\tau W_0$ yields
\[
 \lambda\norm{W_0\nabla u_\ve}_2^2
 \le C\big(1+\norm{W_0\nabla u_\ve}_2\big).
\]
For each fixed $\ve$ the test follows by smooth cutoffs tending to one,
since $W_0\nabla u_\ve\in L^2$ by convolution. Weak compactness gives
the first assertion. Since $W_0^{-1}\in L^2$, it also gives
$\nabla\pi\in L^1$. The product rule and $|b|\le Cw$ give $b\pi\in H^1$.

On $\Sigma_2$ the vector $2b-\Div a$ has bounded weak derivative and
grows at most linearly. Thus $\norm{\nabla F}_2\le C$ by the first
assertion. For $v=\partial_k\pi$ we obtain
\[
 \Div(a\nabla v)
 =\Div\big(\partial_kF-(\partial_k a)\nabla\pi\big).
\]
Both $v$ and the vector on the right are uniformly in $L^2$. Repeating
the mollification argument with weight one proves
$\norm{\nabla v}_2\le C$ for every $k$.
\end{proof}

\subsection{A bias identity valid at integer exponents}

Take an integer $m>\max\{2,\beta_+\}$ and a smooth probability density
$\omega$ supported on $[-1/m,1/m]$. We use the binomial construction of
Goldenshluger and Lepski~\cite[eq.~(3.3)]{GL} in each coordinate,
\begin{equation}\label{eq:kernel}
 K_j(v)=\sum_{k=1}^{m}(-1)^{k+1}\binom mk k^{-1}\omega(v/k).
\end{equation}
These signed kernels have integral one and support in $[-1,1]$.
For $S_{j,h}f=\int K_j(v)f(\,\cdot-hv e_j)\dd v$, a change of variables
gives the exact identity
\begin{equation}\label{eq:identity}
 (I-S_{j,h})f=(-1)^m\int\omega(u)\Delta_{j,-hu}^m f\dd u .
\end{equation}
If $\beta_j\ge r$, then
$\norm{\Delta_{j,t}^m\pi}_2\le 2^{m-m_j}L_j|t|^{\beta_j}$.
If $\beta_j<r$, Lemma~\ref{lem:sob} and repeated integration of the
weak derivative give
$\norm{\Delta_{j,t}^m\pi}_2\le2^{m-r}|t|^r\norm{\partial_j^r\pi}_2$.
In both cases \eqref{eq:identity} bounds the directional bias by
$C h^{\alpha_j}$ for $\al=\bta^{(r)}$. Telescoping the product of the
$S_{j,h_j}$ and using $\norm{S_{j,h_j}}_{2\to2}\le\norm{K_j}_1$ yields
\begin{equation}\label{eq:bias}
 \norm{K_h*\pi-\pi}_2^2\le C\sum_{j=1}^d h_j^{2\alpha_j}.
\end{equation}
No pointwise Taylor expansion of $\pi$ is required.

\subsection{The covariance integral and the bandwidth ratio}

Put $f_x(y)=K_h(x-y)$ and $k(t,x)=\Cov(f_x(X_0),f_x(X_t))$.
Stationarity gives
\begin{equation}\label{eq:var}
 \Var(\widehat\pi_{h,T}(x))=
 \frac2T\int_0^T(1-t/T)k(t,x)\dd t .
\end{equation}
For $0<t\le1$, the Gaussian upper bound in \eqref{eq:heat} factors
coordinate by coordinate. In each factor we may use the supremum of
the kernel or that of the one-dimensional Gaussian. Consequently,
\[
 \sup_{x,y}P_t|f_x|(y)\le C J_h(t),\qquad
 J_h(t)=\prod_{j=1}^d\max(h_j,\sqrt t)^{-1}.
\]
This bound is independent of the centre of the Gaussian. We have
$\int\mu|f_x|\dd x=\norm K_1$ and
$\sup_x\mu|f_x|\le\norm\pi_\infty\norm K_1$.
Using $J_h(t)\ge1$ and integrating the covariance in $x$ gives
\[
 \int_{\R^d}|k(t,x)|\dd x\le C J_h(t)\quad(0<t\le1).
\]
For $t\ge1$, use \eqref{eq:mix} on $f_x$ and integrate first in $x$,
obtaining
\[
 \int_{\R^d}|k(t,x)|\dd x
 \le C e^{-\rho t}\norm K_1^2\mu W_* .
\]
These estimates also justify integration of \eqref{eq:var} over all
space.

For this calculation relabel the coordinates so that $h_1\le\cdots\le h_d$
and put $H=\prod_{j=3}^d h_j$. Empty products equal one. We have
\begin{equation}\label{eq:split}
 \int_0^1 J_h(t)\dd t
 \le \frac1H\left\{
 \int_0^{h_2^2}\frac{\dd t}{h_2\sqrt t}
 +\int_{h_2^2}^{h_3^2}\frac{\dd t}{t}
 +\int_{h_3^2}^{1}\frac{h_3\dd t}{t^{3/2}}\right\}
 \le\frac{4+2\log(h_3/h_2)}{H}.
\end{equation}
The middle integrand is exact on its interval. On $(0,h_2^2)$ we
also have $J_h(t)\ge1/(h_2^2H)$. Hence
$\int_0^1 J_h(t)\dd t\asymp G(h)$. The long-time contribution is
absorbed since $G(h)\ge1$. Stationarity gives
$\E\widehat\pi_{h,T}=K_h*\pi$, so adding \eqref{eq:bias} proves
\eqref{eq:risk}.

\subsection{Sharpness of the variance bound}

At the reference model $b_0(x)=-x/2$, $\sigma_0=I_d$, the correlation
of each coordinate at lag $t$ is $s_t=e^{-t/2}$. Write
$H_h=\operatorname{diag}(h_1,\ldots,h_d)$ and use the Fourier transform
$\widehat K(\xi)=\int e^{-i\ip{\xi}{x}}K(x)\dd x$. By Plancherel's
identity and the Gaussian law of $X_t-X_0$,
\begin{equation}\label{eq:fourier}
 \int k(t,x)\dd x=(2\pi)^{-d}\int
 |\widehat K(H_h\xi)|^2 e^{-(1-s_t)|\xi|^2}
                    (1-e^{-s_t|\xi|^2})\dd\xi .
\end{equation}
In particular, this integral is nonnegative at every lag, even for a
signed kernel. Choose $a_*>0$ so that $|\widehat K|\ge1/2$ on
$[-2a_*,2a_*]^d$. For $0<t\le1$ put $w_j=\max(h_j,\sqrt t)$ and
restrict \eqref{eq:fourier} to
$\xi_j\in[a_*/w_j,2a_*/w_j]$. On this box $|\xi|\ge a_*$,
$t|\xi|^2\le4da_*^2$ and $s_t\ge e^{-1/2}$. The integrand is bounded
below by a positive constant, and the volume is $a_*^d J_h(t)$.
Integrating over $0<t\le1$ in \eqref{eq:var} completes the proof of
Proposition~\ref{prop:risk}. This calculation concerns the variance of
a particular estimator. A lower bound over all estimators requires the
testing argument in Section~\ref{sec:lower}.

\subsection{Choice of bandwidths}

Take $\al=\bta^{(r)}$, $\delta=U_T(\al)^{1/2}$ and
$h_j=\delta^{1/\alpha_j}$. The bandwidths are ordered, and
\[
 \prod_{j=3}^d h_j=\delta^{q(\al)},\qquad
 1+\log(h_3/h_2)=1+D(\al)\log(1/\delta)\asymp\ell_T(\al).
\]
Indeed $\log(T/\ell_T)\asymp\log T$ uniformly in the asserted range.
Both terms in \eqref{eq:risk} are of order $\delta^2$, since
$\delta^{2+q(\al)}=\ell_T(\al)/T$. Restriction to $A$ proves
$\Risk_T(A,\Sigma_r)\le C U_T(\bta^{(r)})$, in particular the upper
bound for $\Sigma_2$ in \eqref{eq:exact}.

\section{A Fourier estimator using quadratic covariation}\label{sec:correct}

At high frequencies we can use more of the continuous record than its
occupation measure. The path reveals the first spatial derivatives of
the covariance matrix at the points it visits. We first identify the
particular combination of derivatives needed for estimation.

\subsection{What is observable along the path}

For $n\in\mathbb S^{d-1}$ define
\[
 g_n(y)=(n^\top a(y)n)^{-1},\qquad
 c_n(y)=\nabla g_n(y)\cdot a(y)n .
\]
Uniform ellipticity and the bound on $Da$ imply that $c_n$ and all its
angular derivatives of any fixed order are bounded uniformly in $y$.

\begin{lemma}\label{lem:observe}
A single measurable rule on the continuous path space recovers
$c_n(X_s)$ simultaneously for all $s\in[0,T]$ and all unit vectors $n$,
almost surely under each model in $\Sigma_1$.
\end{lemma}

\begin{proof}
Use quadratic covariations along the dyadic partitions of $[0,T]$.
The first covariation and its derivative give
\[
 [X^i,X^j]_s=\int_0^s a_{ij}(X_u)\dd u,\qquad
 A_{ij}(s)=\frac{\mathrm d}{\mathrm ds}[X^i,X^j]_s=a_{ij}(X_s).
\]
For clarity, stop on bounded balls and write $X=M+B$ as the sum of
its martingale and drift parts. On a mesh of size $h$, the error at grid
points in the quadratic variation of a scalar martingale component $M^i$
is $2\int_0^\cdot (M^i_u-M^i_{\lfloor u\rfloor_h})\dd M^i_u$,
where $\lfloor u\rfloor_h$ is the left grid point. Its expected squared
maximum is $O_T(h)$ by the maximal inequality and It\^o isometry.
Dyadic summability, continuity and polarization give almost sure uniform
convergence of the cumulative sums. Terms involving $B$ vanish by
finite variation and continuity. Removing the stopping proves the
first assertion.

Use the recovered $A_{ij}$ to form a second covariation. Increments of
$a_{ij}(X)$ have a first-order Taylor expansion along the path. The sum
of the absolute errors after multiplication by $\Delta X^k$ is bounded by
\[
 \omega_{Da}\big(\max|\Delta X|\big)\sum|\Delta X|^2=o(1),
\]
where the modulus is taken on a compact neighbourhood of the path.
The discrete covariation measures of $X$ have bounded total variations
along this sequence and converge against continuous weights. Applying
this to $\partial_l a_{ij}(X_s)$ gives
\[
 C_{ijk}(s)=\frac{\mathrm d}{\mathrm ds}[A_{ij},X^k]_s
       =\sum_l\partial_l a_{ij}(X_s)a_{lk}(X_s),\qquad
 c_n(X_s)=-\frac{\sum_{i,j,k}n_i n_j n_k C_{ijk}(s)}
                        {(n^\top A(s)n)^2}.
\]
Thus the argument requires only $C^1$ regularity of $a$. All derivatives
in time are derivatives of integrals with continuous integrands.
Piecewise linear interpolation of the sums and continuous difference
quotients, one-sided at the endpoints, implement the construction by
limits of measurable maps. Use zero on paths where these limits or
the ellipticity test fail.
\end{proof}

\subsection{The stationary equation in each frequency direction}

Write $J=a\nabla\pi-F$, with $F$ as in \eqref{eq:stationary}.
Lemma~\ref{lem:sob} gives $J\in L^1\cap L^2$ and $b\pi\in H^1$ with
uniform bounds. For $0\ne\xi=tn$, where $t=|\xi|$, let
\[
 B_n=g_n(b\cdot n)\pi,\qquad Z_n=\nabla g_n\cdot J .
\]
With the Fourier convention of \eqref{eq:fourier}, we claim that
\begin{equation}\label{eq:frequency}
 t^2\widehat\pi(\xi)=-it\,\widehat{c_n\pi}(\xi)
                     -2it\,\widehat B_n(\xi)-\widehat Z_n(\xi).
\end{equation}
Indeed, test $\Div J=0$ against $g_n(y)e^{-i\xi\cdot y}$. Smooth
approximation on compact sets and then cutoffs tending to one justify
the test, since $J\in L^1$ and $g_n,\nabla g_n$ are bounded. Integration
by parts gives
\[
 \int e^{-i\xi\cdot y}g_n n\cdot a\nabla\pi\dd y
  =it\,\widehat\pi(\xi)-\widehat{c_n\pi}(\xi)
   -\widehat{g_n(n\cdot\Div a)\pi}(\xi).
\]
The last term cancels the divergence term from $F$. This proves
\eqref{eq:frequency}.

The substitution $n=\xi/|\xi|$ requires a uniform estimate. Extend
the formulas for $g_n,c_n,B_n,Z_n$ to
$\mathcal D=\{n:1/2<|n|<2\}$. For an integer $m_0>d/2$ use
\begin{equation}\label{eq:sphere}
 \sup_{|n|=1}|u(n)|^2\le C\sum_{|\nu|\le m_0}
     \int_{\mathcal D}|\partial_n^\nu u(n)|^2\dd n .
\end{equation}
This follows by multiplying by a smooth cutoff equal to one near the
sphere, applying Fourier inversion and using Cauchy--Schwarz with
the integrable weight $(1+|\zeta|^2)^{-m_0}$. Differentiation in $n$
uses only bounded matrices and denominators bounded below by $\lambda/4$.
The spatial gradients of the resulting derivatives of $g_n$ are bounded
by the bound on $Da$. Consequently
$\norm{\partial_n^\nu B_n}_{H^1}+\norm{\partial_n^\nu Z_n}_2\le C$.
By \eqref{eq:sphere}, Fubini and Plancherel,
\begin{equation}\label{eq:directional}
 \int_{\R^d}\sup_{|n|=1}\left\{|\xi|^2|\widehat B_n(\xi)|^2+
                                  |\widehat Z_n(\xi)|^2\right\}\dd\xi
 \le C .
\end{equation}
The squared $L^2$ error from retaining only the first term of
\eqref{eq:frequency} after division by $t^2$ on $t\ge R$ is therefore
at most $CR^{-4}$.

\subsection{Two frequency boxes}

Write $\al=\bta^{(1)}$, $\boldsymbol\gamma=\bta^{(2)}$. For
$0<\delta<1$ let $h_j=\delta^{1/\alpha_j}$,
$H_j=\delta^{1/\gamma_j}$ and
$\mathcal B(v)=\{\xi:|\xi_j|\le v_j^{-1},\ 1\le j\le d\}$.
Thus $\mathcal B(H)\subseteq\mathcal B(h)$. For a bounded weight $u$
define the empirical Fourier transform
\[
 M_T(u,\xi)=\frac1T\int_0^T e^{-i\xi\cdot X_s}u(X_s)\dd s .
\]
Our estimator $\widetilde\pi_\delta$ is the inverse Fourier transform
of the following function,
\begin{equation}\label{eq:estimator}
 \mathcal F\widetilde\pi_\delta(\xi)=
 \begin{cases}
 M_T(1,\xi),&\xi\in\mathcal B(H),\\[2pt]
 -i|\xi|^{-1}M_T(c_{\xi/|\xi|},\xi),
        &\xi\in\mathcal B(h)\setminus\mathcal B(H),\\[2pt]
 0,&\xi\notin\mathcal B(h).
 \end{cases}
\end{equation}
The function is square integrable and Hermitian since $c_{-n}=-c_n$.
Lemma~\ref{lem:observe} makes \eqref{eq:estimator} a real-valued
estimator based solely on the observation.

The first box contributes no bias by stationarity. Every point in the
second region exceeds the coarse cutoff in a coordinate with $\beta_j<2$,
so $|\xi|\ge\delta^{-1/2}$. Equations \eqref{eq:frequency} and
\eqref{eq:directional} bound the squared bias in this region by
$C\delta^2$. Outside the fine box, the directional differences give
\[
 \int_{|\xi_j|>1/h_j}|\widehat\pi(\xi)|^2\dd\xi
 \le C\int_0^1\norm{\Delta_{j,uh_j}^{m}\pi}_2^2\dd u
 \le C h_j^{2\alpha_j}.
\]
Indeed $\int_0^1|e^{ivu}-1|^{2m}\dd u$ is bounded below for $|v|\ge1$
by continuity and its strictly positive limit as $|v|\to\infty$.
The difference estimate is the one proved before \eqref{eq:bias}.
The total squared bias is therefore at most $C\delta^2$.

\subsection{Variance of the corrected frequencies}

For deterministic bounded $u$ and any $v\in(0,1]^d$ we have
\begin{equation}\label{eq:box}
 \int_{\mathcal B(v)}\E|M_T(u,\xi)-\widehat{u\pi}(\xi)|^2\dd\xi
 \le C\norm u_\infty^2 G(v)/T.
\end{equation}
Choose a smooth product probability kernel supported sufficiently close
to zero that its transform has modulus at least $1/2$ on $[-1,1]^d$.
In the covariance proof of \eqref{eq:risk}, replace $f_x(y)$ by
$u(y)K_v(x-y)$. Each absolute bound acquires at most one factor
$\norm u_\infty$ per copy of the kernel. Plancherel and the lower
bound on the transform prove \eqref{eq:box}. By \eqref{eq:sphere}, the
same bound with a fixed constant holds with the supremum over $|n|=1$
of the centred squared errors for $u=c_n$ inside the integral. Indeed
one applies \eqref{eq:box} to each $\partial_n^\nu c_n$ and integrates
over $\mathcal D$.

The first box costs at most $CG(H)/T$. On a shell
$(2s)^{-1}<|\xi|\le s^{-1}$, $s=2^{-k}$ for $k\ge0$, the second
region is contained in $\mathcal B(h\vee s)$, where the maximum is
coordinatewise. The multiplier has modulus at most $2s$. Extending
the sum to all such shells, the high-frequency variance is at most
\[
 \frac{C}{T}\sum_{k\ge0}2^{-2k}G(h\vee 2^{-k}).
\]
For ordered $h$ this sum without $C/T$ is bounded by $C\,G_4(h)$,
where
\begin{equation}\label{eq:g4}
 G_4(h)=
 \begin{cases}
  1,&d=3,\\
  1+\log(1/h_4),&d=4,\\
  (1+\log(h_5/h_4))/\prod_{j=5}^d h_j,&d\ge5 .
 \end{cases}
\end{equation}
To see this, the terms with $s\le h_3$ sum to at most
$Ch_3^2/\prod_{j=3}^d h_j$, by summing
$s^2(1+\log(h_3/s))$. For $s>h_3$ the logarithm in $G$ vanishes.
When $d=3$ the summand is $s$. For $d\ge4$ the terms with
$h_3<s\le h_4$ sum to at most $C/\prod_{j=5}^d h_j$.
Above $h_4$ the summand is $1/\prod_{j=5}^d\max(h_j,s)$.
It is one for $d=4$. For $d\ge5$ it is constant up to $h_5$ and
decreases at least geometrically thereafter as $s$ doubles. These
bounds prove \eqref{eq:g4} and the risk inequality
\begin{equation}\label{eq:corrected}
 \sup_{\Sigma_1}\E\norm{\widetilde\pi_\delta-\pi}_2^2
 \le C\left\{\delta^2+\frac{G(H)+G_4(h)}{T}\right\}.
\end{equation}

\subsection{Balancing the two variance terms}

Put $q_2=q(\boldsymbol\gamma)$ and
$\delta_0=U_T(\boldsymbol\gamma)^{1/2}$. Then $G(H)/T\le C\delta_0^2$
at $\delta=\delta_0$, as in Section~\ref{sec:upper}. In dimensions
three and four, $G_4(h)$ grows at most logarithmically and is absorbed
by $\delta_0^{-q_2}$. In higher dimensions, write
\[
 a_j^*=\alpha_j^{-1},\quad b_j^*=\gamma_j^{-1}=\min(a_j^*,1/2),
 \quad p=\sum_{j=5}^d a_j^*,\quad E=a_4^*-a_5^* .
\]
We then have $G_4(h)=\delta^{-p}(1+E\log(1/\delta))$.
For fixed exponents this is $O(\delta^{-q_2})$ whenever $p<q_2$
or $p=q_2$ and $E=0$.

The comparison is uniform in the following cases. If $\beta_5\ge2$,
then $q_2-p=b_3^*+b_4^*$ is bounded away from zero on a bounded range
of exponents. If $\beta_5<2$, the first three terms of $q_2$ equal
$1/2$. In dimension five $q_2-p\ge1/2$. In dimension six,
\[
 q_2-p=3/2+b_6^*-a_5^*-a_6^*
 \ge 2(1-a_5^*)\ge 2E .
\]
Hence $\delta^{q_2-p}(1+E\log(1/\delta))$ stays bounded even as the
gap tends to zero. This proves the claimed upper bound in
\eqref{eq:rough}.

Finally, if $\beta_5\le1$, then $q(\al)=2+p$ and
$D(\al)=E=0$. Take
$\delta=\max\{\delta_0,T^{-1/(2+p)}\}$ in \eqref{eq:corrected}.
The coarse variance decreases as $\delta$ increases and
$G_4(h)/T=\delta^{-p}/T\le\delta^2$. This gives the upper bound in
\eqref{eq:two}.

\subsection{When the covariance function is supplied}

There is a useful distinction between knowing $a$ on all of space and
recovering its values along the path. In the former experiment put
$\delta=\delta_0$ and keep the empirical estimate on $\mathcal B(H)$.
Let $u_0$ be its inverse transform, extended in frequency by zero
outside this box. On $L^2(\R^d)$ define $\mathcal C$ by
\[
 \mathcal F(\mathcal C v)(\xi)=
 \frac{-i\,\one_{\mathcal B(h)\setminus\mathcal B(H)}(\xi)}{|\xi|}
                   \widehat{c_{\xi/|\xi|}v}(\xi).
\]
First define this expression on smooth compactly supported functions.
Equation \eqref{eq:sphere} and Plancherel give
$\norm{\mathcal C v}_2\le C\delta^{1/2}\norm v_2$, since every angular
derivative of the multiplier $c_n(y)$ up to order $m_0$ is uniformly
bounded. Thus the operator extends to $L^2$ and has norm at most $1/2$
for large $T$. All its coefficients are known. Use the convergent series
$\widehat\pi^{\,a}=\sum_{k=0}^\infty\mathcal C^k u_0$.

By \eqref{eq:directional} and the fine-box tail bound,
$\norm{(I-\mathcal C)\pi-\E u_0}_2\le C\delta$.
Equation \eqref{eq:box} bounds $\E\norm{u_0-\E u_0}_2^2$ by $C\delta^2$.
Applying $(I-\mathcal C)^{-1}$ proves the upper rate $U_T(\boldsymbol\gamma)$
in every dimension. The lower construction in Section~\ref{sec:lower}
uses the single matrix $I_d$, so supplying $a$ does not affect that
lower bound.

\section{A multiscale lower bound with fixed diffusion matrix}\label{sec:lower}

Throughout this section assume \eqref{eq:slack}. We work near the
Gaussian model and change only the drift. First we show how to pass
from an orthogonal construction on a cube to the prescribed loss set.
This step matters when $A$ has empty interior.

\subsection{A testing inequality on sets of positive measure}

Let $B$ be a cube of side at most one and let $(\psi_i)_{i\in I}$ be a
finite orthonormal family supported in $B$. Consider invariant densities
and associated path laws of the form
\[
 \pi_\theta=\ph+\sum_{i\in I}\theta_i c_i\psi_i,\qquad
 \theta\in\{-1,1\}^I,\qquad \PP_\theta=\mathop{\rm Law}_\theta(X_{[0,T]}),
\]
where $c_i>0$. Write $\theta^i$ for the vector obtained by reversing
sign $i$. Total variation distance is the supremum of the absolute
difference of probabilities over measurable events.

\begin{lemma}[Localization]\label{lem:local}
Suppose $\norm{\PP_\theta-\PP_{\theta^i}}_{\tv}\le1/2$ for all $i,\theta$.
Every estimator satisfies
\begin{equation}\label{eq:local}
 \sup_\theta\E_\theta\norm{\widehat\pi-\pi_\theta}_{L^2(A)}^2
 \ge \frac14\sum_i c_i^2-
              \int_{B\setminus A}\sum_i c_i^2\psi_i(x)^2\dd x .
\end{equation}
\end{lemma}

\begin{proof}
Extend the estimator by $\ph$ outside $A$ and denote the extension by
$\widetilde\pi$. Under the uniform prior on signs, use the sign of
$\ip{\widetilde\pi-\ph}{\psi_i}_{L^2(B)}$ to guess $\theta_i$, breaking
ties arbitrarily. Conditional on the other signs, the average error
probability is at least $(1-\norm{\PP_\theta-\PP_{\theta^i}}_{\tv})/2$.
A wrong decision costs at least $c_i^2$ in that coefficient. Bessel's
inequality gives the first term on the right of \eqref{eq:local} for
the average loss on $B$. On $B\setminus A$ the extension is deterministic,
and averaging the squared perturbation cancels all cross terms. Subtract
this contribution and bound the average loss on $A$ by its supremum.
\end{proof}

In both constructions below, for a common scale $S_T>0$ we prove
\begin{equation}\label{eq:mass}
 \sum_i c_i^2\ge c_* |B|S_T,\qquad
 \sup_x\sum_i c_i^2\psi_i(x)^2\le C_* S_T .
\end{equation}
The counting and overlap constants $c_*,C_*$ are independent of the
side of $B$ once $T$ is sufficiently large for that cube. Choose $B$
centred at a Lebesgue density point of $A$ so that
$|B\setminus A|\le c_* |B|/(8 C_*)$. If $A=\R^d$ take any fixed unit
cube. Lemma~\ref{lem:local} then gives a lower bound $c_* |B|S_T/8$.
The cube is fixed before the perturbation amplitude is chosen.

\subsection{Resolutions and coefficients}

In this section set $\al=\bta^{(2)}$, $q=q(\al)$,
$\ell=\ell_T(\al)$ and $\delta=(\ell/T)^{1/(2+q)}$.
Define integers and a scale factor by
\[
 k_j=\left\lfloor\frac{\log_2(1/\delta)}{\alpha_j}\right\rfloor
       \quad(2\le j\le d),\qquad
 F=\prod_{j=3}^d 2^{k_j},\qquad M=1+k_2-k_3.
\]
Since $\al$ is ordered, $M\ge1$. We shall use
\begin{equation}\label{eq:count}
 F\asymp\delta^{-q},\qquad
 M\asymp1+D(\al)\log(1/\delta)\asymp\ell,\qquad
 MF/T\asymp\delta^2 .
\end{equation}
Indeed $1+\lfloor u\rfloor-\lfloor v\rfloor$ lies between
$(1+u-v)/2$ and $2+u-v$ for $u\ge v$. This gives the comparison even
if $D(\al)$ tends to zero.

Take a real compactly supported orthonormal mother wavelet $\psi$ with
regularity $C^m$ and zero integral, where $m>\max\{\beta_+,2\}$
is an integer. Such wavelets exist by Daubechies~\cite{Dau}.
Write $\psi_{k,n}(x)=2^{k/2}\psi(2^kx-n)$. At each level
$k_3\le k\le k_2$ use the tensor products
\[
 \Psi_{k,n}(x)=\psi_{k,n_1}(x_1)\psi_{k,n_2}(x_2)
                    \prod_{j=3}^d\psi_{k_j,n_j}(x_j).
\]
Let $I_k$ contain all integer translates $n\in\mathbb Z^d$ for which the
supporting rectangle lies in $B$. The tensors form an orthonormal family
across all levels. At a fixed level, only a bounded number of rectangles
cover any point. Counting the translates separately in each coordinate
gives
\begin{equation}\label{eq:translate}
 |I_k|\asymp |B|\,2^{2k} F,\qquad
 \sup_x\sum_{n\in I_k}\Psi_{k,n}(x)^2\le C 2^{2k} F .
\end{equation}
For example, on an interval of length $b$ the number at resolution $k$
is $b2^k+O_\psi(1)$. The smallest resolution $k_d$ tends to infinity
uniformly, so the constants in \eqref{eq:translate} are independent of $B$
for large $T$.

For a small fixed $\ve>0$, put
\begin{equation}\label{eq:cube}
 c_k=\frac{\ve}{\sqrt T\,2^k},\qquad
 u_k=\sum_{n\in I_k}\theta_{k,n}c_k\Psi_{k,n},\qquad
 u_\theta=\sum_{k=k_3}^{k_2}u_k,\qquad \pi_\theta=\ph+u_\theta .
\end{equation}
By \eqref{eq:translate}, each level contributes order
$\ve^2 |B|F/T$ to the squared norm. Summing over levels proves
\eqref{eq:mass} with $S_T=\ve^2 MF/T$.

\subsection{Admissibility of the whole family}

We first control the coefficients of the stochastic differential
equation. Bounded overlap gives, for multi-indices $\gamma$ with
$|\gamma|\le2$,
\[
 \norm{\partial^\gamma u_k}_\infty
 \le C\ve\sqrt{F/T}\,2^{k|\gamma|},
\]
since $k_j\le k$ for $j\ge3$. Thus
$\norm{u_\theta}_\infty\le C\ve\delta\sqrt M=o(1)$. For first and
second derivatives the sum is geometric, and
\begin{equation}\label{eq:derbound}
 \norm{\nabla u_\theta}_\infty+\norm{D^2u_\theta}_\infty
 \le C\ve\sqrt{F/T}\,2^{2k_2}
 \le C\ve\delta^{1-2/\alpha_2}/\sqrt M\le C\ve .
\end{equation}
This inequality explains the threshold two in the perturbation.
The perturbations have zero integral, and $\inf_B\ph>0$. Hence for all
large $T$, $\pi_\theta$ is a positive probability density, uniformly
bounded away from zero on $B$.

Define the coefficients by
\begin{equation}\label{eq:rev}
 \sigma_\theta=I_d,\qquad b_\theta=\tfrac12\nabla\log\pi_\theta .
\end{equation}
They agree with the reference pair outside $B$. On $B$ the preceding
bounds yield
$\norm{b_\theta-b_0}_\infty+\norm{Db_\theta-Db_0}_\infty\le C_B\ve$.
In particular $\ip{x}{b_\theta(x)}\le
-|x|^2/2+C_B\ve |x|$, which gives \eqref{eq:drift} with the original
constants for small $\ve$. The other coefficient restrictions follow
from \eqref{eq:slack}. The identity
$2b_\theta\pi_\theta=\nabla\pi_\theta$ gives zero stationary current.
More explicitly, $\int\Lop_\theta f\,\pi_\theta\dd x=0$ for
$f\in C_c^\infty(\R^d)$ by integration by parts. For the globally
Lipschitz coefficients used here the conservative martingale problem
on these tests, augmented by constants, is well posed. The invariance
criterion of Echeverr\'ia~\cite{Ech} therefore applies. Uniqueness follows
from Lemma~\ref{lem:erg}.

The key regularity check is in $L^2$. Put $s_j(k)=k$ for $j=1,2$ and
$s_j(k)=k_j$ otherwise. Bounded overlap at one level, applied to the
functions and their $m_j$th derivatives, gives
\[
 \norm{\Delta_{j,t}^{m_j}u_k}_2
 \le C\ve\sqrt{|B| F/T}\,
      \min\{1,(2^{s_j(k)}|t|)^{m_j}\}.
\]
After differencing in any single direction, at least one of the first
two coordinates is unchanged. Orthogonality in that coordinate makes
the differenced functions from distinct levels orthogonal. As
$2^{s_j(k)}\le\delta^{-1/\beta_j}$, we obtain
\begin{align}
 \norm{\Delta_{j,t}^{m_j}u_\theta}_2^2
 &=\sum_k\norm{\Delta_{j,t}^{m_j}u_k}_2^2
 \le C\ve^2|B|\frac{MF}{T}\delta^{-2}|t|^{2\beta_j}
 \le C\ve^2 |B|\,|t|^{2\beta_j} . \label{eq:orth}
\end{align}
Here we used $\min(1,z^{m_j})\le z^{\beta_j}$.
Taking $\ve$ sufficiently small in view of \eqref{eq:slack} proves
membership of every pair in $\Sigma_2$. Summing the norms before
squaring in \eqref{eq:orth} would have cost an extra factor $M$.

\subsection{Information in one sign}

Let $\theta'$ differ from $\theta$ at $(k,n)$ only. On $B$ the
densities have a common positive lower bound and bounded first
derivatives. Their difference is $\pm2c_k\Psi_{k,n}$. Consequently
\[
 \kl(\pi_\theta,\pi_{\theta'})\le C_B c_k^2,\qquad
 \int|b_\theta-b_{\theta'}|^2\pi_\theta\dd x
       \le C_B c_k^2(1+2^{2k}).
\]
The first estimate uses the chi-squared upper bound on relative entropy.
For the second, subtract the two logarithmic derivatives and use
$\norm{\nabla\Psi_{k,n}}_2\le C2^k$. The drift difference is bounded,
so Novikov's condition holds on each finite time interval. Girsanov's
formula and stationarity, including the change of initial law, give
\begin{align}
 \kl(\PP_\theta,\PP_{\theta'})
 &=\kl(\pi_\theta,\pi_{\theta'})
   +\frac T2\int |b_\theta-b_{\theta'}|^2\pi_\theta\dd x
 \le C_B\ve^2 .\label{eq:entropy}
\end{align}
See also L\'eonard~\cite{Leonard} for the path-space entropy identity.
Choose $\ve$ small enough that Pinsker's inequality bounds the total
variation distance by $1/2$. This choice works for all levels and all
$T$ sufficiently large. Lemma~\ref{lem:local} and
\eqref{eq:count}--\eqref{eq:cube} now yield
\[
 \Risk_T(A,\Sigma_2)\ge c_B\ve^2 MF/T\ge c\,U_T(\bta^{(2)}).
\]
Every member of the testing family has $a=I_d$, so access to $a$
has no effect on the test. This proves the lower bounds in
\eqref{eq:exact} and \eqref{eq:rough} and the first term in
\eqref{eq:two}.

\section{A lower bound from unvisited rectangles}\label{sec:speed}

We retain \eqref{eq:slack}. Continuous observation reveals the quadratic
variation along the path. Changing the diffusion matrix can invalidate a
likelihood comparison such as \eqref{eq:entropy}. Instead we couple the
processes until the path reaches the rectangle where their coefficients
differ.

\subsection{Local changes of speed}

Now take $\al=\bta^{(1)}$, $q=q(\al)$, $\ell=\ell_T(\al)$, and let
$0<\kappa\le1$ be a constant to be chosen. Set
\begin{equation}\label{eq:speedscales}
 \delta=(\kappa\ell/T)^{1/q},\qquad
 h_1=h_2=\delta^{1/\alpha_2},\qquad
 h_j=\delta^{1/\alpha_j}\quad(j\ge3),\qquad v=\prod_{j=1}^d h_j.
\end{equation}
Fit disjoint rectangles $R_i$ of side lengths $h_j$ and centres $x_i$
in a cube $B$ chosen as in Section~\ref{sec:lower}. A rectangular grid
provides $\asymp|B|/v$ such sets, with disjoint interiors. Fix a smooth
function $g$ supported in $(-1/2,1/2)^d$ with zero integral and unit
$L^2$ norm. Write $g_i(x)=g(H_h^{-1}(x-x_i))$ and put
\[
 u_\theta=\ve\delta\sum_i\theta_i g_i,\qquad
 \pi_\theta=\ph+u_\theta .
\]
The functions $g_i/\sqrt v$ are orthonormal. With
$c_i=\ve\delta\sqrt v$, the estimates \eqref{eq:mass} hold for
$S_T=\ve^2\delta^2$. Disjointness gives
\[
 \norm{u_\theta}_\infty\le C\ve\delta,\qquad
 \norm{\nabla u_\theta}_\infty\le C\ve\delta/h_2\le C\ve .
\]
Using the smaller of the bounds from the $L^2$ norm and the $m_j$th
derivative gives
\[
 \norm{\Delta_{j,t}^{m_j}u_\theta}_2
 \le C\ve |B|^{1/2}\delta\min\{1,(|t|/h_j)^{m_j}\}
 \le C\ve |B|^{1/2}|t|^{\beta_j},
\]
because $\delta\le h_j^{\beta_j}$ for every $j$.

For $\ve$ small define
\begin{equation}\label{eq:speed}
 s_\theta=\frac{\ph}{\pi_\theta},\qquad
 b_\theta=s_\theta b_0,\qquad
 \sigma_\theta=\sqrt{s_\theta}\,I_d .
\end{equation}
The speed equals one off $B$ and
$\norm{s_\theta-1}_\infty+\norm{\nabla s_\theta}_\infty\le C_B\ve$.
As $b_0$ is bounded on $B$, the coefficients satisfy the same structural
bounds by \eqref{eq:slack}. The generator is $s_\theta\Lop_0$ and
$s_\theta\pi_\theta=\ph$. Hence
$\int \Lop_\theta f\,\pi_\theta\dd x=\int\Lop_0 f\,\ph\dd x=0$
on smooth compactly supported functions. The invariance criterion used
in Section~\ref{sec:lower} gives $\pi_\theta$ as the stationary density.
Thus the family lies in $\Sigma_1$ with all constants fixed.

\subsection{Hitting a single rectangle}

Fix a closed rectangle $R=R_i$ and let $2R$ denote its concentric
dilation by two. For any $y\in R$, \eqref{eq:heat} gives
\begin{equation}\label{eq:visit}
 \PP_{\theta,y}(X_t\in 2R)
 \ge c_B\prod_{j=1}^d\min(1,h_j/\sqrt t),\qquad 0<t\le1 .
\end{equation}
Indeed, the flow from $y$ moves by at most $C_Bt$ up to time one.
Integrate the lower Gaussian bound on the box
$|z_j-y_j|\le \tfrac12\min(h_j,\sqrt t)$, which lies in $2R$.
Since $h_1=h_2$, integrating \eqref{eq:visit} first up to $h_2^2$
and then from $h_2^2$ to $h_3^2$ gives
\begin{equation}\label{eq:sojourn}
 \inf_{y\in R}\E_{\theta,y}\int_0^1\one_{2R}(X_t)\dd t
 \ge c_B h_2^2\{1+\log(h_3/h_2)\}.
\end{equation}
Let $\tau$ be the first hitting time of $R$. Under the stationary law,
the expected time in $2R$ up to $T+1$ is at most $(T+1)Q\,2^dv$.
On $\{\tau\le T\}$ that time includes the occupation of $2R$ in the
unit interval following $\tau$. The strong Markov property and
\eqref{eq:sojourn} therefore imply
\begin{equation}\label{eq:hitting}
 \PP_\theta(\tau\le T)
 \le C_B\frac{T\prod_{j=3}^d h_j}{1+\log(h_3/h_2)}
 = C_B\frac{\kappa\ell}{1+D(\al)\log(1/\delta)}
 \le C'_B\kappa .
\end{equation}
Here $q$ stays in a compact subset of $(0,\infty)$. Thus
$\log(1/\delta)=q^{-1}\log(T/(\kappa\ell))$
is at least $c\log T$ uniformly for $\kappa\le1$ and large $T$.

For neighbouring sign vectors, couple the initial values maximally
and drive both equations by the same Brownian motion independent of
the initial pair. On equality of the initial values, pathwise uniqueness
keeps the paths together until entry into $R$. The coupling inequality
and \eqref{eq:hitting} give
\[
 \norm{\PP_\theta-\PP_{\theta^i}}_{\tv}
 \le \tfrac12\norm{\pi_\theta-\pi_{\theta^i}}_1
          +\PP_\theta(\tau\le T)
 \le C\ve\delta v+C'_B\kappa .
\]
Fix $\kappa$ small and then take $T$ large to make this at most $1/2$.
Applying Lemma~\ref{lem:local} proves
$\Risk_T(A,\Sigma_1)\ge c\delta^2\asymp V_T(\bta^{(1)})$.
This finishes the proof of Theorem~\ref{thm:main}.

\paragraph{When the second lower bound matters.}
Take $d=7$ and $\beta_j=1$ for every $j$. The fixed-matrix construction
gives $T^{-4/9}$, whereas \eqref{eq:hitting} gives the larger lower
bound $T^{-2/5}$. Thus even with continuous observation, allowing an
unknown matrix with only a bounded first derivative can change the
minimax order. In this example the corrected estimator attains
$T^{-2/5}$, whereas supplying the covariance on all of space yields
$T^{-4/9}$.

\section{Invariant densities with a directional cusp}\label{sec:cusp}

A directional cusp separates the $L^2$ and H\"older conditions even
in the regimes where the minimax bounds agree.

\begin{proposition}\label{prop:cusp}
Fix $1/2<s<1$, $r\in\{1,2\}$ and
$r+s\le\beta_2\le\cdots\le\beta_d<\infty$. For suitable fixed class
constants there is a pair in $\Sigma_r$ with invariant density in
$\N_2((r+s,\beta_2,\ldots,\beta_d),L)$ that fails to be $C^{r+s}$ in
the first coordinate near zero. For $r=2$ one can take $\sigma=I_d$.
\end{proposition}

\begin{proof}
Set $\xi=s-1/2\in(0,1/2)$. Choose $\chi,\eta_0\in C_c^\infty(\R)$ with
$\chi=1$ near zero, $\int\eta_0=1$ and $\eta_0$ supported away from zero.
Define
\[
 g(x)=\chi(x)|x|^\xi-c_\xi\eta_0(x),\qquad
 c_\xi=\int\chi(u)|u|^\xi\dd u,\qquad
 G_0(x)=\int_{-\infty}^x g(u)\dd u .
\]
Then $G_0$ is compactly supported and $C^1$. Write
$\Delta_t g=g(\cdot+t)-g$. For $0<|t|\le1$, the contribution of
$|x|\le2|t|$ to $\norm{\Delta_tg}_2^2$ is $O(|t|^{2\xi+1})$. On the
complement the mean value theorem and a fixed support bound $C_0>2$
give
\[
 \norm{\Delta_tg}_2^2
 \le C\left(|t|^{2\xi+1}+t^2+
       t^2\int_{2|t|}^{C_0}u^{2\xi-2}\dd u\right)
 \le C|t|^{2s}.
\]
For $|t|\ge1$ the estimate follows from $g\in L^2$.

Fix $c>0$. For small $\ve>0$ choose the first coordinate's variance
and drift according to the table
\[
 \begin{array}{c|cc}
   & a_r(x) & b_r(x)\\ \hline
 r=1 & 1+\ve G_0(x) & -c\tanh x\\
 r=2 & 1 & -c\tanh x+\ve G_0(x)
 \end{array}
\]
Both pairs are globally Lipschitz with bounded first derivatives, and
$a_r\ge1/2$. The density
\begin{equation}\label{eq:cusp}
 p_r(x)=\frac1{Z_r a_r(x)}
 \exp\left(\int_0^x\frac{2b_r(u)}{a_r(u)}\dd u\right)
\end{equation}
has exponential tails and finite normalizing constant $Z_r$.
The identity $(a_r p_r)'=2b_r p_r$ verifies stationarity. For the two
choices we have, respectively,
\[
 p_1'=\frac{2b_1p_1}{a_1}-\ve\frac{p_1}{a_1}g,\qquad
 p_2''=\big(-2c\,\operatorname{sech}^2 x+4b_2^2\big)p_2+2\ve p_2g.
\]
Thus $p_r^{(r)}=U_r+V_rg$, where $U_r\in H^1(\R)$, both multipliers
are bounded and Lipschitz, and $V_r(0)\ne0$. These assertions follow
from \eqref{eq:cusp}, bounded first derivatives of the coefficients
and exponential decay off a compact interval. The product difference
formula gives $\norm{\Delta_t p_r^{(r)}}_2\le C|t|^s$ for $|t|\le1$.
Repeated integration yields
\[
 \norm{\Delta_t^{r+1}p_r}_2
 \le |t|^r\norm{\Delta_t p_r^{(r)}}_2\le C|t|^{r+s}.
\]
Large increments are again controlled by the $L^2$ norm. On the other
hand,
$p_r^{(r)}(x)-p_r^{(r)}(0)=V_r(0)|x|^\xi+O(|x|)$.
Since $\xi<s$, the directional H\"older condition fails. In fact,
$p_1\notin H^2(\R)$, since an $H^1(\R)$ derivative would have increments
bounded by $C|x|^{1/2}$ by Cauchy--Schwarz, whereas $\xi<1/2$.

In the other coordinates take independent scalar diffusions of
unit variance and drift $-c\tanh x$. Their common density $p_*$ is
proportional to $(\cosh x)^{-2c}$ and has square-integrable derivatives
of every order. The product density
$\pi(x)=p_r(x_1)\prod_{j=2}^d p_*(x_j)$ has the required difference
bounds by Fubini's theorem. The diagonal diffusion coefficient has
first entry $\sqrt{a_r}$ and all other entries one. Finally
$\sum_j x_j b_j(x_j)\le -c\sum_j|x_j|+C$ because
$|u|-u\tanh u$ is bounded and the drift perturbation has compact
support in its scalar coordinate. This verifies the radial drift
condition with suitable constants.
\end{proof}

\section{Conclusion}

The logarithmic factor in Theorem~\ref{thm:main} counts the resolutions
at which drift perturbations carry equal integrated energy. At
$\beta_2<\beta_3=2$, the correction in \eqref{eq:estimator} removes the
logarithm from the occupation bound. It uses continuous observation
to recover the covariance and its first derivatives along the path.

Spatial coverage determines how far this information goes. Different
local speeds can produce identical observations until the path enters
the region where the speeds differ. When every $\beta_j\le1$, this
effect matches the drift contribution at $d=6$ and determines the
minimax rate in higher dimensions.

\end{document}